\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Lean Formalization of the Classical Seifert van Kampen Groupoid Theorem},
pdfauthor={Arthur Freitas Ramos; David Barros Hulak; Ruy J. G. B. de Queiroz},
pdfsubject={Exposition of the ordinary fundamental groupoid pushout for two open sets},
pdfkeywords={Seifert van Kampen, fundamental groupoid, categorical pushout, Lean 4, Mathlib}}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\PiOne}{\Pi_1}
\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\I}{[0,1]}
\newcommand{\decl}[1]{{\small\nolinkurl{#1}}}
\newcommand{\source}[2]{\href{https://github.com/Arthur742Ramos/classical-svk-lean/blob/874680e16db88b4a41daadf56eafbac79fd2f748/#1}{#2}}
\title[Classical Seifert van Kampen in Lean]{A Lean Formalization of the Classical Seifert van Kampen Groupoid Theorem}
\author{Arthur Freitas Ramos}
\author{David Barros Hulak}
\author{Ruy J. G. B. de Queiroz}
\thanks{Author ORCID identifiers: Arthur Freitas Ramos,
\href{https://orcid.org/0009-0003-3568-0325}{0009-0003-3568-0325};
David Barros Hulak,
\href{https://orcid.org/0009-0002-8056-1774}{0009-0002-8056-1774};
Ruy J. G. B. de Queiroz,
\href{https://orcid.org/0000-0003-1482-0977}{0000-0003-1482-0977}.}
\thanks{Copyright 2026 the authors. Licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.}
\date{September 30, 2026}
\begin{document}
\begin{abstract}
We explain a Lean 4 formalization of the classical Seifert van Kampen theorem
for the full fundamental groupoid. For an arbitrary topological space covered
by two open subsets, the inclusion-induced square of ordinary continuous-path
fundamental groupoids is a pushout in the category of categories. Every point
is retained as an object; no basepoint, connectedness, or separation hypothesis
is required. The development identifies an auxiliary directed path category
for the indiscrete preorder with Mathlib's fundamental groupoid through
strictly inverse functors and naturality equalities. It then assembles the
pushout universal property from attributed path-subdivision and homotopy-grid
helpers adapted from the directed-topology formalization of Basold, Bruin, and
Lawson. We describe the descent construction, its transfer to ordinary
fundamental groupoids, and the statement and verification boundaries of the
exact artifact registered in Palomar. This is an expository account of a
classical theorem and an existing formal artifact, with no claim of
mathematical novelty or formalization priority.
\end{abstract}
\maketitle
\raggedbottom

\section{Scope and mathematical context}

The Seifert van Kampen theorem expresses a local-to-global principle for
paths: information on two open subsets and their overlap determines the
fundamental groupoid of their union. The groupoid formulation keeps all
endpoints of paths available. It therefore accommodates disconnected
intersections without selecting one point that could fail to represent
an entire component. Brown's Theorem 3.4, with its full-groupoid case in
Section 5, is the classical mathematical source relevant here
\cite{Brown1967}. The selected formal statement is the two-open-set,
all-object version, rather than Brown's more general treatment of chosen
sets of objects.

This note explains the Lean artifact registered as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-09-25-000004\&version=1}{PALOMAR-2026-09-25-000004, version 1}
\cite{PalomarSVK}. All implementation claims refer to the registered commit
\nolinkurl{874680e16db88b4a41daadf56eafbac79fd2f748}
of \emph{classical-svk-lean} \cite{ClassicalArtifact}.
The public record, rather than a moving branch or an older candidate named
in a README, determines this pin. Its theorem is
\decl{ClassicalSVK.seifert_van_kampen_groupoid} in
\source{Solution.lean}{\texttt{Solution.lean}}.

The substantive proof infrastructure is shared with a prior formalization
of directed topology. Basold, Bruin, and Lawson formalized a directed van
Kampen theorem in Lean \cite{BasoldBruinLawson2024}. The present artifact
specializes the directedness relation to the indiscrete preorder, reuses
attributed subdivision and homotopy-grid helpers, and transfers a directly
assembled universal property to Mathlib's ordinary fundamental groupoid.
The selected proof does not call the packaged directed van Kampen theorem.
This distinction identifies the actual dependency; it does not make the
inherited descent construction an independently authored proof.

Our purpose is to connect the mathematical statement with the source
interfaces and recorded verification. We claim neither a new topological
theorem nor priority for a formalization. The discussion below distinguishes
proved declarations from explanatory mathematical notation and from
historical verification reports.

\section{The ordinary fundamental groupoid and the exact statement}

\subsection{Objects and path classes}
Let $X$ be a topological space. A path from $x$ to $y$ is a continuous map
$p\colon\I\to X$ with $p(0)=x$ and $p(1)=y$. Two such paths represent the
same morphism when there is a homotopy $H\colon\I\times\I\to X$ between
them that fixes both endpoints throughout. The fundamental groupoid
$\PiOne(X)$ has the points of $X$ as objects and these path classes as
morphisms. Constant paths supply identities, concatenation supplies
composition, and path reversal supplies inverses.

The implementation uses Mathlib's
\decl{FundamentalGroupoid}, \decl{Path}, and
\decl{Path.Homotopic.Quotient} \cite{MathlibPinned}. A continuous map
$f\colon X\to Y$ induces a functor $\PiOne(f)$ by mapping points and
postcomposing path representatives. The groupoid functor is
\decl{FundamentalGroupoid.fundamentalGroupoidFunctor}.
Thus the theorem concerns actual continuous paths in topological subspaces.
It does not replace them by a syntactic computational-path presentation.

Subsets in the statement carry their subspace topologies. In Lean, $U$ is
the subtype $\{x:X\mid x\in U\}$, while $U\cap V$ is the subtype with both
membership proofs. Let
\[
 i_U\colon U\cap V\longrightarrow U,\qquad
 i_V\colon U\cap V\longrightarrow V,\qquad
 j_U\colon U\longrightarrow X,\qquad
 j_V\colon V\longrightarrow X
\]
be the evident inclusions. The source constructs these as continuous maps
in \decl{TopCat}; the two composites from $U\cap V$ to $X$ agree.

\begin{theorem}[Registered classical groupoid statement]\label{thm:svk}
For every topological space $X$ and open subsets $U,V\subseteq X$ with
$U\cup V=X$, the square
\begin{equation}\label{eq:square}
\begin{array}{ccc}
\PiOne(U\cap V)&\xrightarrow{\ \PiOne(i_U)\ }&\PiOne(U)\\
\big\downarrow\scriptstyle\PiOne(i_V)&&
\big\downarrow\scriptstyle\PiOne(j_U)\\
\PiOne(V)&\xrightarrow{\ \PiOne(j_V)\ }&\PiOne(X)
\end{array}
\end{equation}
is a pushout in $\Cat$, after viewing each groupoid as a category.
\end{theorem}

This is the mathematical reading of
\decl{ClassicalSVK.completeStatement}. Its quantified context supplies a
topological-space instance and the hypotheses that $U$ and $V$ are open
and $U\cup V$ is the universal set. Lean encodes these using
\decl{TopologicalSpace}, \decl{IsOpen}, and \decl{Set.univ}. There is no chosen basepoint, nonemptiness,
path-connectedness, Hausdorff condition, or manifold assumption. The conclusion
is Mathlib's \decl{IsPushout}, applied after
\decl{CategoryTheory.Grpd.forgetToCat}. The theorem is therefore stated
in the ordinary category of categories and functors, not just inside the
category of groupoids and not as a homotopy pushout.

\subsection{The strict universal property}
Write $I_U,I_V,J_U,J_V$ for the four functors in
\eqref{eq:square}. For a target category $C$ in the relevant universe,
suppose that functors
\[
 F_U\colon\PiOne(U)\to C,\qquad F_V\colon\PiOne(V)\to C
\]
satisfy the equality
\begin{equation}\label{eq:compat}
 F_U\circ I_U=F_V\circ I_V.
\end{equation}
The pushout assertion says that there is a unique functor
$F\colon\PiOne(X)\to C$ with
\begin{equation}\label{eq:factor}
 F\circ J_U=F_U,\qquad F\circ J_V=F_V.
\end{equation}
These are equalities of functors, including their actions on objects.
The statement does not start with a chosen natural isomorphism between
the restrictions. A bicategorical gluing problem with isomorphism-valued
compatibility would need a different formulation.

This strictness is useful for understanding the implementation. At a
point of the overlap, \eqref{eq:compat} equates the two object values,
so the descent construction can transport morphisms between literally
equal target objects. Its endpoint casts are proof bookkeeping for these
identifications, not extra path-connectedness assumptions.

\begin{remark}[Based groups and disconnected overlaps]
For $x\in X$, the usual fundamental group $\pi_1(X,x)$ is the automorphism
group of $x$ in $\PiOne(X)$. Retaining all objects allows the statement
to cover a disconnected overlap, whose different components can contribute
different connecting paths. The familiar based amalgamated-product theorem
requires its own hypotheses and comparison argument. Taking an automorphism
group at one object is not, by itself, a pushout-preserving operation.
The registered declaration proves the full-groupoid pushout, not a separate
based-group presentation or an explicit computation for a particular space.
\end{remark}

\section{The indiscrete preorder bridge}

\subsection{Why every ordinary path becomes directed}
The helper library describes directed spaces and directed path classes.
To use it for ordinary topology, the bridge equips $X$ with the preorder
\begin{equation}\label{eq:preorder}
 x\preceq y\quad\Longleftrightarrow\quad\mathrm{True}.
\end{equation}
This is \decl{ClassicalSVK.universalPreorder}. The word \emph{indiscrete}
here describes the order relation, not the topology of $X$. The original
topology remains unchanged. Since every pair of points is ordered,
all monotonicity conditions into $X$ are automatic.

The map \decl{pathToDipath} therefore takes any ordinary
\texttt{Path x y} to a \texttt{Dipath x y} with the same underlying
continuous map. Forgetting directedness recovers the original path by
\decl{pathToDipath_toPath}. The same relation is used on the relevant
subtypes, so this observation applies to $U$, $V$, and $U\cap V$ as well.
No local connectivity argument is involved.

There are also two implications at the level of homotopies. The declaration
\decl{dipathDihomotopic_to_pathHomotopic} sends directed path equivalence
to ordinary endpoint-preserving homotopy. The source's directed equivalence
is the equivalence closure of directed homotopies, so the proof handles
reflexivity, symmetry, and transitivity. In the other direction,
\decl{pathHomotopic_to_dipathDihomotopic} promotes an ordinary homotopy:
the extra directedness requirement is again automatic under
\eqref{eq:preorder}. These proofs justify lifting the maps to quotients.

\subsection{Strictly inverse functors}
Let $D(X)$ denote the auxiliary fundamental category for the indiscrete
preorder, and let $P(X)=\PiOne(X)$ denote the ordinary groupoid viewed as
a category. The bridge defines
\[
 R_X\colon D(X)\to P(X),\qquad S_X\colon P(X)\to D(X).
\]
Both functors preserve the underlying point. Their actions on morphisms
are the quotient lifts
\decl{directedClassToPathClass} and
\decl{pathClassToDirectedClass}. Quotient induction reduces inverse
identities to the corresponding equalities of path representatives.
The functors also preserve identities and composition.

The source proves the equalities
\begin{equation}\label{eq:inverse}
 S_X\circ R_X=\mathrm{id}_{D(X)},\qquad
 R_X\circ S_X=\mathrm{id}_{P(X)}.
\end{equation}
They are recorded in
\source{ClassicalSVK/Bridge/Iso.lean}{\texttt{Bridge/Iso.lean}} as
\decl{directedToClassical_comp_classicalToDirected} and
\decl{classicalToDirected_comp_directedToClassical}.
Thus the bridge gives an isomorphism of categories in $\Cat$, stronger
than merely specifying inverse functors up to natural isomorphism.
It does not assert that the two Lean types are definitionally identical.

For an inclusion $f\colon A\to B$, let $D(f)$ and $P(f)$ be its induced
functors. The bridge additionally proves
\begin{equation}\label{eq:natural}
 R_B\circ D(f)=P(f)\circ R_A,\qquad
 S_B\circ P(f)=D(f)\circ S_A.
\end{equation}
These are \decl{directedToClassical_naturality} and
\decl{classicalToDirected_naturality}, in the two naturality modules.
In the selected proof they are instantiated for all four inclusions.
These equalities ensure that the path-class identification respects the
whole cover diagram, not just each of its four categories in isolation.

\section{Descent from path subdivision and homotopy grids}

The central helper module is
\source{Lean4/path_descent_helpers.lean}{\texttt{Lean4/path\_descent\_helpers.lean}}.
It is extracted from the pinned directed-topology source's
\decl{Lean4/directed_van_kampen.lean}. The constructions below describe
its specialization to \eqref{eq:preorder}; the helper code itself is
attributed infrastructure, not a new construction of this note.

\subsection{Objects and covered paths}
Take compatible functors from $D(U)$ and $D(V)$ to $C$, denoted by
$G_U$ and $G_V$. On a point $x\in X$, the helper
\decl{FunctorOnObj} uses $G_U(x)$ if $x\in U$ and $G_V(x)$ otherwise.
The cover supplies membership in $V$ in the second case. If a point lies
in both sets, compatibility gives equality of the two possible object
values. The declarations \decl{functorOnObj_apply_one} and
\decl{functorOnObj_apply_two} expose these identifications.

A path is \emph{covered} when its entire image lies in one cover member.
For such a path, restrict it to the corresponding subtype, apply the
appropriate functor, and transport its source and target to the chosen
object values. The helper \decl{FunctorOnHomOfCovered} implements this
operation. When the image lies in both members, the path is a path in
$U\cap V$, and compatibility proves the two assignments equal through
\decl{functorOnHomOfCoveredAux_equal}. This is the first local gluing step.

\subsection{An arbitrary path and independence of subdivision}
For a continuous path $p\colon\I\to X$, the preimages of $U$ and $V$
form an open cover of the compact unit interval. A finite subdivision
can be chosen so that every subpath is covered. The formal infrastructure
uses equal subdivisions indexed by a natural number: \decl{Dipath.covered_partwise.has_subpaths}
in \decl{Lean4/path_cover.lean} proves existence of the needed
\decl{covered_partwise} data.

If $p_1,\ldots,p_N$ are consecutive reparametrized subpaths, the proposed
value is the composite of their covered-path values:
\begin{equation}\label{eq:pathvalue}
 L([p])=L_0([p_N])\circ\cdots\circ L_0([p_1]).
\end{equation}
Here $L_0$ denotes the local assignment, and our conventional right-to-left
composition agrees with the chronological order of the path pieces.
The source writes this as a left-to-right categorical composite using
Lean's category notation. Endpoint casts align adjacent morphisms.

Two points must be checked before \eqref{eq:pathvalue} defines descent.
First, the value of a covered path must agree with the value obtained
by splitting it. This uses the functor law on each cover member and
endpoint-preserving reparametrization. Second, different permitted
subdivision sizes must give the same composite. The helper refines
subdivisions and compares them at a common size. In its indexing,
$n$ describes $n+1$ pieces, so the common refinement size is governed
by the product of the piece counts. The key declarations are
\decl{functorOnHomOfCoveredPartwise_refine} and
\decl{functorOnHomOfCoveredPartwise_unique}.

The assignment \decl{FunctorOnHomAux} chooses one subdivision using
\decl{Classical.choose}. Its subsequent theorem
\decl{functorOnHomAux_apply} allows any valid subdivision to compute the
same value. Hence the chosen data do not affect the resulting morphism.
Further lemmas establish the constant-path and concatenation laws.
This use of classical choice concerns selecting finite witnesses; the
artifact does not provide an executable algorithm that computes fundamental
groupoids from arbitrary topological spaces.

\subsection{Homotopy invariance}
A path assignment must also descend through the homotopy quotient.
For an endpoint-preserving homotopy $H\colon\I\times\I\to X$, the
preimages of $U$ and $V$ cover the compact square. A sufficiently fine
rectangular grid has every rectangle mapped into one member. The
existence result is
\decl{DirectedMap.Dihomotopy.coveredPartwise_exists} in
\decl{Lean4/dihomotopy_cover.lean}.

Inside a covered rectangle, the two routes along its boundary represent
homotopic paths in the same subspace, so the local functor equates their
values. The helper combines these equalities across columns and rows.
Its proof handles intermediate paths whose endpoints vary, and then
specializes to the endpoint-preserving case. The fixed exterior sides
contribute identities, yielding equality of the values of the original
paths. The formal assembly includes
\decl{functorOnHomAux_of_partwise_covered_dihomotopic} and finally
\decl{functorOnHomAux_of_dihomotopic}; the latter respects the full
symmetric equivalence closure of directed homotopy.

The quotient lift \decl{FunctorOnHom} is now well defined. Identity and
composition lemmas combine it with \decl{FunctorOnObj} to form
\decl{DirectedVanKampen.PushoutFunctor.Functor}, which we denote by
$L\colon D(X)\to C$. The factorization lemmas
\decl{functor_comp_left} and \decl{functor_comp_right} show that $L$
restricts exactly to the initial functors. The lemma \decl{functor_uniq}
compares objects using the cover and compares morphisms using covered
pieces of a subdivision. It proves equality of any other extending
functor with $L$.

\section{Assembling and transferring the pushout}

In \source{ClassicalSVK/Pushout.lean}{\texttt{ClassicalSVK/Pushout.lean}},
the declaration \decl{ClassicalSVK.classicalOpenCoverPushout}
first constructs the auxiliary inclusion square. It uses
\decl{PushoutAlternative.isPushout_alternative}, whose hypothesis is
the strict unique-extension property for compatible functors. The proof
supplies the descent functor and the three factorization and uniqueness
lemmas just described. This produces a pushout for $D(U\cap V)$,
$D(U)$, $D(V)$, and $D(X)$.

The ordinary pushout is then built explicitly through the bridge. To see
the transfer, start with a compatible pair $F_U,F_V$ for $P(U),P(V)$.
Define
\[
 G_U=F_U\circ R_U,\qquad G_V=F_V\circ R_V.
\]
Naturality \eqref{eq:natural} transports their compatibility to the
auxiliary overlap. Auxiliary descent provides $L\colon D(X)\to C$.
Set
\begin{equation}\label{eq:transfer}
 F=L\circ S_X\colon P(X)\to C.
\end{equation}
For example,
\[
 F\circ P(j_U)
 =L\circ S_X\circ P(j_U)
 =L\circ D(j_U)\circ S_U
 =G_U\circ S_U
 =F_U,
\]
using naturality, auxiliary factorization, and
$R_U\circ S_U=\mathrm{id}_{P(U)}$. The argument for $V$ is the same.

If $F'$ is another ordinary extension, then $F'\circ R_X$ extends
$G_U,G_V$ by naturality. Auxiliary uniqueness forces
$F'\circ R_X=L$. Composing with $S_X$ and using
$R_X\circ S_X=\mathrm{id}_{P(X)}$ gives $F'=F$. This also explains why
strict inverse identities are especially convenient: the target of the
proof is a strict pushout in $\Cat$.

In the source, \decl{toDirectedCocone} transports an ordinary pushout
cocone, \decl{liftDesc} gives its mediating morphism, and
\decl{PushoutCocone.IsColimit.mk} packages the factorization and uniqueness
proofs. The final use of \decl{IsPushout.of_isColimit} exposes the claimed
square. \texttt{Solution.lean} introduces the quantified space, sets,
and open-cover hypotheses and applies this result. These constructions,
rather than an invocation of \decl{DirectedVanKampen.directed_van_kampen},
are the route followed by the selected theorem.

\section{Statement boundary and recorded verification}

\subsection{A challenge is not an implementation proof}
The repository separates a closed statement from its proof.
\source{Challenge.lean}{\texttt{Challenge.lean}} imports only the following
Mathlib modules:
\begin{itemize}
\item \decl{Mathlib.AlgebraicTopology.FundamentalGroupoid.Basic};
\item \decl{Mathlib.CategoryTheory.CommSq};
\item \decl{Mathlib.CategoryTheory.Limits.Shapes.Pullback.IsPullback.Basic}.
\end{itemize}
It defines \decl{completeStatement} and gives the selected theorem one
intentional \decl{sorry} placeholder. This is a comparator challenge,
not a proof. \texttt{Solution.lean} does not import that module; it repeats
the same statement and proves it through \texttt{ClassicalSVK.Pushout}.
The selected implementation and its project-local import closure contain
no \decl{sorry}, \decl{admit}, or new \decl{axiom} declaration in the
source inspected for this note.

The comparator configuration selects both the theorem
\decl{ClassicalSVK.seifert_van_kampen_groupoid} and the definition
\decl{ClassicalSVK.completeStatement}. The independent statement copy
helps keep the mathematical specification readable without importing the
auxiliary directed infrastructure into the challenge. Comparing the
statement is important because a proof of a changed proposition would
not establish the advertised theorem.

\subsection{Version pins and evidence}
The registered artifact uses Lean
\decl{leanprover/lean4:v4.35.0-rc2} and Mathlib commit
\nolinkurl{065356127b1dc0016f66b7283ce0ce2c4055aa55}.
The directed-topology source baseline is commit
\nolinkurl{009529606c66d37ef93b4b81b8587f71ce4d2c56}
\cite{DirectedArtifact}. Its copied module tree is compatibility-ported
into the repository; it is not a second unpinned Lake dependency.
\decl{Lean4/vendor-manifest.json} records source and port hashes, while
\decl{Lean4/PORTING.md} records 26 compatibility-ported files and the
extracted descent helper.

The immutable Palomar record \cite{PalomarSVK} reports registration on
September 25, 2026, for the source commit used here. It records the selected
theorem and statement, the toolchain and dependency pins, the permitted
axioms \decl{propext}, \decl{Classical.choice}, and \decl{Quot.sound},
and mechanical verification on September 24, 2026. Its verification
section identifies the workflow run and named kernels
\decl{nanoda} and \decl{con-ron}. These are recorded artifact-verification
facts; they are not a fresh Lean compilation performed for this manuscript.

The source provides reproducibility commands for building the challenge
and solution, auditing the compiled closed statement, checking axioms and
package structure, and reconciling provenance. In order, they are:
\begin{quote}\small\ttfamily
lake build Challenge Solution\par
lake env lean scripts/check-closed-statement.lean\par
python scripts/check-axioms.py\par
python scripts/check-package.py\par
python scripts/check-provenance.py
\end{quote}
The axiom script queries the selected theorem through Lean and checks its
exact dependency set. The provenance script checks both immutable upstream
hashes and the selected import graph, including exclusion of the packaged
directed theorem. Reading these scripts explains their intended checks;
it does not itself execute them.

Preparation of this note involved source and registry inspection and
compilation of the TeX manuscript. We do not claim a new end-to-end Lean
build or an independent human line-by-line review. The pinned repository's
README and verification prose contain pre-registration status statements.
For present registration status, the later immutable public registry record
is the relevant evidence. Registry registration and its reported checks do
not certify the prose exposition, mathematical novelty, or journal peer
review.

\section{Provenance and related formalizations}

Brown is credited for the classical groupoid theorem. Basold, Bruin, and
Lawson are credited for the directed-topology formalization and the
subdivision and homotopy-grid infrastructure used here. Mathlib supplies
the ordinary path groupoid, continuous maps, subspaces, and categorical
pushout APIs. The bridge and explicit transfer identify how these source
components meet. The selected theorem is a specialization and integration
of attributed prior work, not an assertion of independent authorship of
its helper lemmas.

The repository also discloses earlier computational-path developments at
commit \nolinkurl{257c659b7973aeda900d86a5da73b208712c7523}
\cite{ComputationalPathsArtifact}. Its provenance record reports no reuse
of source files or proof terms from that project. The formal objects in the
registered theorem are the ordinary continuous-path groupoids of actual
subspaces. This difference in model should be preserved when comparing
artifacts; a theorem about a symbolic presentation is not automatically
the same formal statement.

A related Isabelle/HOL entry by Ramos, Hulak, and de Queiroz
\cite{IsabelleSVK} treats a based fundamental-group theorem, with a point
in the overlap and a path-connected intersection. Its published description
states a bijection with a carrier-based amalgamated free product and an
encode/decode proof architecture. The present repository reports no reuse
of Isabelle source or proof. We make no formal cross-system equivalence
claim and no assertion that one artifact subsumes every result of the other.

The registered Lean project's metadata identifies Arthur Freitas Ramos
as its author and responsible maintainer. The three names on this note
are the manuscript authors; that authorship list does not retroactively
change the source project's recorded authorship. Its first-party code is
Apache-2.0 licensed, the vendored directed-topology code retains the MIT
notice in \decl{Lean4/LICENSE.md}, and Mathlib retains its own licensing.
The CC BY 4.0 license on this manuscript and its TeX source does not
relicense those dependencies.

\section{Concluding scope and disclosure}

The main interface is a strict universal property: compatible functors
on the two ordinary fundamental groupoids extend uniquely to the whole
space. The proof engineering makes three boundaries explicit. Homotopy
classes must be preserved when moving between path models; the bridge
must respect the inclusion diagram; and the chosen finite subdivisions
must yield a value independent of choices and representatives. These
are the points at which the source connects classical topological descent
to the exact Mathlib statement.

The artifact covers arbitrary two-open-set covers, including disconnected
or empty overlaps. It does not separately formalize the general arbitrary
open-cover theorem, a chosen-basepoint presentation, a bicategorical
pushout, higher homotopy excision, or particular fundamental-group
computations. Such directions would require additional statements and
proofs beyond the registered declaration.

\paragraph{AI assistance and human understanding.}
This manuscript was drafted primarily with GPT-6.1 assistance, including
exposition, source alignment, and typesetting. The pinned repository's
metadata separately reports GPT-6-Astra assistance for proof engineering,
provenance review, and package preparation. Some human understanding
informed the work; no claim is made that every listed author independently
understands every formal proof step. The model-assisted review of this
manuscript is not independent human peer review, and archive acceptance
would not establish such review.

\paragraph{Availability.}
The complete Lean development, dependency and provenance records, and
verification scripts are available at the pinned repository
\cite{ClassicalArtifact}; the registered public record is
\cite{PalomarSVK}. The manuscript source archive contains only
\texttt{main.tex} and \texttt{references.bib}. The Lean code remains in
its separately licensed source repository.

\bibliographystyle{amsplain}
\bibliography{references}

@article{Brown1967,
  author = {Brown, Ronald},
  title = {Groupoids and {Van Kampen}'s Theorem},
  journal = {Proceedings of the London Mathematical Society (3)},
  volume = {17},
  number = {3},
  year = {1967},
  pages = {385--401},
  doi = {10.1112/plms/s3-17.3.385},
  note = {\url{https://doi.org/10.1112/plms/s3-17.3.385}}
}

@inproceedings{BasoldBruinLawson2024,
  author = {Basold, Henning and Bruin, Peter and Lawson, Dominique},
  title = {The Directed {Van Kampen} Theorem in {Lean}},
  booktitle = {15th International Conference on Interactive Theorem Proving (ITP 2024)},
  editor = {Bertot, Yves and Kutsia, Temur and Norrish, Michael},
  series = {Leibniz International Proceedings in Informatics},
  volume = {309},
  publisher = {Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik},
  year = {2024},
  pages = {8:1--8:18},
  doi = {10.4230/LIPIcs.ITP.2024.8},
  note = {\url{https://doi.org/10.4230/LIPIcs.ITP.2024.8}}
}

@misc{ClassicalArtifact,
  author = {Ramos, Arthur Freitas},
  title = {Classical {Seifert--van Kampen} theorem for the fundamental groupoid},
  year = {2026},
  howpublished = {Lean repository, registered commit
    \nolinkurl{874680e16db88b4a41daadf56eafbac79fd2f748}},
  note = {\url{https://github.com/Arthur742Ramos/classical-svk-lean/tree/874680e16db88b4a41daadf56eafbac79fd2f748}. Accessed September 30, 2026}
}

@misc{PalomarSVK,
  author = {{Palomar Registry}},
  title = {Classical {Seifert--van Kampen} theorem for the fundamental groupoid},
  year = {2026},
  howpublished = {Immutable registry record PALOMAR-2026-09-25-000004, version 1},
  note = {Registered September 25, 2026.
    \url{https://data.palomar-registry.org/entries/PALOMAR-2026-09-25-000004-v1.json}. Accessed September 30, 2026}
}

@misc{MathlibPinned,
  author = {{Mathlib Contributors}},
  title = {{Mathlib} fundamental groupoid and categorical infrastructure},
  year = {2026},
  howpublished = {Source repository, commit
    \nolinkurl{065356127b1dc0016f66b7283ce0ce2c4055aa55}},
  note = {\url{https://github.com/leanprover-community/mathlib4/tree/065356127b1dc0016f66b7283ce0ce2c4055aa55}. In particular, \nolinkurl{Mathlib/AlgebraicTopology/FundamentalGroupoid/Basic.lean}. Accessed September 30, 2026}
}

@misc{DirectedArtifact,
  author = {Lawson, Dominique},
  title = {Directed-Topology-{Lean}-4},
  year = {2024},
  howpublished = {Source repository, pinned commit
    \nolinkurl{009529606c66d37ef93b4b81b8587f71ce4d2c56}},
  note = {Attribution and baseline specified by the registered artifact's vendor manifest.
    \url{https://github.com/Dominique-Lawson/Directed-Topology-Lean-4/tree/009529606c66d37ef93b4b81b8587f71ce4d2c56}. Accessed September 30, 2026}
}

@misc{ComputationalPathsArtifact,
  author = {Ramos, Arthur Freitas},
  title = {{ComputationalPathsLean}},
  year = {2026},
  howpublished = {Related source repository, snapshot
    \nolinkurl{257c659b7973aeda900d86a5da73b208712c7523}},
  note = {\url{https://github.com/Arthur742Ramos/ComputationalPathsLean/tree/257c659b7973aeda900d86a5da73b208712c7523}. Relationship described in the registered artifact's provenance record. Accessed September 30, 2026}
}

@misc{IsabelleSVK,
  author = {Ramos, Arthur Freitas and Hulak, David Barros and de Queiroz, Ruy Jose Guerra Barretto},
  title = {The Classical {Seifert--van Kampen} Theorem},
  howpublished = {Archive of Formal Proofs},
  year = {2026},
  month = may,
  note = {Entry dated May 9, 2026.
    \url{https://isa-afp.org/entries/Seifert-Van-Kampen.html}. Accessed September 30, 2026}
}
\end{document}